\documentclass{amsart}
 
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
 
\numberwithin{equation}{section}
 
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
 
\begin{document}
 
\title[Monotonicity for the median of the gamma distribution]{Monotonicity for the median of the gamma distribution}
 
\author{See Hai Ong}
 
 
\begin{abstract}
Let $\nu(k)$ be the median of the gamma distribution with shape parameter $k>0$ and unit scale. In 2021, R.~F.~Lyon observed that the single function $A(k)=2^{1/k}\nu(k)-k$ describes $\nu$ well at every scale. He conjectured that $A$ lies between its two limits $e^{-\gamma}$ (as $k\to0^+$) and $\log 2-\frac13$ (as $k\to\infty$), and that it decreases monotonically between them. The first conjecture was proved by Lyon in 2023, while the second has remained open. In this paper, we provide a proof that $A'(k)<0$ for every $k>0$.
 
The proof rests on an everywhere-positive series for the lower incomplete gamma function, which yields exact expressions for $\nu'(k)$ and for the derivative of $y(k)=2^{1/k}\nu(k)$ in which no cancellation occurs. With these, the ranges $k\le 0.25$ and $k\ge 6.05$ are handled by explicit inequalities, and the compact range $[0.25,6.05]$ is covered by $14$ subintervals on each of which a short inequality is checked in $35$-digit interval arithmetic.
\end{abstract}
 
\maketitle
 
\section{Introduction}
 
\subsection{The median of the gamma distribution}
For $k>0$, the gamma distribution with shape $k$ and unit scale has density $t^{k-1}e^{-t}/\Gamma(k)$ on $(0,\infty)$. Its median $\nu(k)$ is the unique positive number with
\begin{equation}\label{eq:median-def}
  P(k,\nu(k)) = \frac12, \qquad\text{where}\qquad P(k,x) := \frac{1}{\Gamma(k)}\int_0^{x} t^{k-1}e^{-t}\,dt
\end{equation}
is the regularized lower incomplete gamma function. Apart from the exponential case $\nu(1)=\log 2$, there is no closed form for $\nu(k)$, and its qualitative behaviour has been studied for some forty years.
 
Chen and Rubin~\cite{CR86} showed that $k-\frac13<\nu(k)<k$, so the median always sits a little below the mean. They also conjectured that the gap $k-\nu(k)$ increases along the integers, which Alzer~\cite{Alz05} proved. Alzer~\cite{Alz06} also proved that $\nu(n)$ is convex for positive integers $n$. Choi~\cite{Cho94}, starting from an equation of Ramanujan, obtained the expansion
\[
  \nu(k) = k - \frac13 + \frac{8}{405k} + \frac{184}{25515k^2} + O(k^{-3}), \qquad k\to\infty,
\]
which was later refined by Adell and Jodr\'a~\cite{AJ08}. For real $k$, Berg and Pedersen showed that $\nu'(k)<1$~\cite{BP06}, the continuous form of the Chen--Rubin conjecture, and that $\nu$ is strictly convex on $(0,\infty)$~\cite{BP08}. They also found the behaviour at the origin~\cite{BP06}: $\nu(k)\sim e^{-\gamma}2^{-1/k}$ as $k\to0^+$, where $\gamma$ is Euler's constant. So $\nu$ vanishes faster than any power of $k$ at the origin.
 
\subsection{\texorpdfstring{Lyon's function $A(k)$}{Lyon's function A(k)}}
The two regimes look very different: super-exponential decay at $0$ and linear growth at $\infty$. Lyon~\cite{Lyo21} noticed that they can be described by one function. Set
\begin{equation}\label{eq:A-def}
  y(k) := 2^{1/k}\nu(k), \qquad A(k) := y(k) - k, \qquad k>0.
\end{equation}
From the asymptotics just quoted (see also Lemma~\ref{lem:origin} below for a self-contained proof at the origin), and since $2^{1/k}=1+\frac{\log 2}{k}+O(k^{-2})$ as $k\to\infty$, we get
\begin{equation}\label{eq:A-limits}
  \lim_{k\to0^+}A(k) = e^{-\gamma}\approx 0.561459,
  \qquad
  \lim_{k\to\infty}A(k) = \log 2-\frac13 \approx 0.359814.
\end{equation}
So $A$ varies only within a band of width about $0.2016$, while $\nu$ ranges over many orders of magnitude. Lyon conjectured~\cite{Lyo21} that $A$ stays strictly between its two limits, which is the same as the two-sided bound
\begin{equation}\label{eq:lyon-bounds}
  2^{-1/k}\Bigl(\log 2-\frac13+k\Bigr) < \nu(k) < 2^{-1/k}\bigl(e^{-\gamma}+k\bigr), \qquad k>0.
\end{equation}
He also conjectured that $A$ is in fact strictly decreasing. He proved~\eqref{eq:lyon-bounds} in~\cite{Lyo23}, where monotonicity is listed as ``the remaining conjecture''. It is still described as open in his recent preprint~\cite{Lyo26}. Our main result (Theorem~\ref{thm:main} below) settles it.
 
\begin{theorem}\label{thm:main}
For every $k>0$ we have $A'(k)<0$. Hence $A$ decreases strictly from $e^{-\gamma}$ to $\log 2-\frac13$ on $(0,\infty)$, and in particular~\eqref{eq:lyon-bounds} holds.
\end{theorem}
 
The last statement is not new~\cite{Lyo23}, but it comes for free.
 
\begin{remark}\label{rem:slope}
Differentiating~\eqref{eq:A-def} shows that $A'(k)<0$ is equivalent to the slope inequality
\begin{equation}\label{eq:slope-form}
  \nu'(k) < R(k) := 2^{-1/k} + \frac{\log 2}{k^2}\,\nu(k).
\end{equation}
Numerically, $R(k)<1$ exactly for $k<k_*\approx 4.1817$. (The accompanying script certifies $R(4.18)<1<R(4.19)$.) For $k>k_*$, on the other hand, $R(k)>1$ and \eqref{eq:slope-form} is weaker than $\nu'<1$. Note also the exact identity
\begin{equation}\label{eq:margin-identity}
  R(k)-\nu'(k) = 2^{-1/k}\bigl(1-y'(k)\bigr) = -2^{-1/k}A'(k),
\end{equation}
which follows from $y'=2^{1/k}\bigl(\nu'-\frac{\log2}{k^2}\nu\bigr)$.
\end{remark}
 
\subsection{Why the monotonicity of \texorpdfstring{$A$}{A} matters}
Apart from settling an open problem, Theorem~\ref{thm:main} has three concrete consequences.
 
\emph{(1) One monotone picture instead of two endpoint inequalities.} The bounds~\eqref{eq:lyon-bounds} say only that $A$ stays inside the band between its two limits, a band of width $e^{-\gamma}-\log2+\frac13\approx0.2016$. Monotonicity says much more: $A$ moves through this band exactly once, with no interior extrema or oscillations, and the two bounds are simply its values at the two ends. In particular every value of $A$ yields a bound. If $0<k_1\le k\le k_2$, then $A(k_2)\le A(k)\le A(k_1)$, that is,
\begin{equation}\label{eq:local-bounds}
  2^{-1/k}\bigl(A(k_2)+k\bigr)\le\nu(k)\le 2^{-1/k}\bigl(A(k_1)+k\bigr), \qquad k\in[k_1,k_2].
\end{equation}
So a finite table of values of $A$ gives two-sided bounds for $\nu$ on all of $(0,\infty)$, and these bounds can be made as tight as we like by refining the table. For instance $\nu(1)=\log 2$ gives $A(1)=2\log2-1\approx0.386294$. Hence
\[
  \nu(k)<2^{-1/k}(2\log 2-1+k)\quad(k>1),\qquad \nu(k)>2^{-1/k}(2\log2-1+k)\quad(0<k<1).
\]
For $k>1$ this improves the upper bound in~\eqref{eq:lyon-bounds}, and for $k<1$ it improves the lower bound.
 
\emph{(2) A sharp differential inequality.} By Remark~\ref{rem:slope}, Theorem~\ref{thm:main} is the slope inequality $\nu'<R$. On $(0,k_*)$, where $k_*\approx4.18$, this is strictly stronger than the Berg--Pedersen bound $\nu'<1$~\cite{BP06}. Near the origin it is far stronger and is in fact sharp to leading order. Write $\nu'=\frac{\log2}{k^2}\nu+2^{-1/k}y'$ and $R=\frac{\log2}{k^2}\nu+2^{-1/k}$. Since $2^{1/k}\nu(k)=y(k)\to e^{-\gamma}$ and $y'$ stays bounded (Lemma~\ref{lem:origin}), the common term $\frac{\log 2}{k^2}\nu$ dominates $2^{-1/k}$, and therefore
\[
  \frac{\nu'(k)}{R(k)}\longrightarrow 1 \qquad (k\to0^+),
\]
whereas $\nu'(k)\to0$. So $R$ captures the exact rate at which $\nu'$ vanishes at the origin.
 
\emph{(3) Closed-form approximations.} Lyon's approximations to $\nu$~\cite{Lyo21,Lyo23,Lyo26} are built by writing $\nu(k)=2^{-1/k}(A(k)+k)$ and interpolating $A$ between its two limits. Equivalently, they approximate the normalized function
\[
  w(k):=\frac{A(k)-(\log2-\frac13)}{e^{-\gamma}-(\log2-\frac13)},
\]
which runs from $1$ to $0$, by simple rational or other elementary functions. Theorem~\ref{thm:main} shows that $w$ is strictly decreasing, so the monotone shape built into these interpolators is the correct one. Combined with~\eqref{eq:local-bounds}, finitely many certified values of $A$ turn such an approximation into one with rigorous error bounds on whole intervals: on $[k_1,k_2]$ the true value of $A$ lies in $[A(k_2),A(k_1)]$. By scaling, all of this transfers to related medians. For example, the median of the $\chi^2_m$ distribution is $2\nu(m/2)$, and the median of the Erlang distribution with $n$ stages and rate $\lambda$ is $\nu(n)/\lambda$.
 
\subsection{How the proof goes}
There are two natural ways to write $A'<0$: the slope inequality~\eqref{eq:slope-form}, and $y'(k)<1$. They are equivalent, but they are not equally convenient to check, and the proof uses each where it works best.
 
\emph{Large $k$.} For $k\ge 6.05$, the inequality $\nu'<1<R$ follows in a few lines from $\nu'<1$ and $\nu(k)>k-\frac13$ (Proposition~\ref{prop:large-k}).
 
\emph{Small $k$.} Near the origin, $\nu'$ and $R$ both tend to $0$ and their difference is tiny. For example, $R-\nu'\approx 5\times10^{-7}$ at $k=0.05$ and $\approx5\times10^{-4}$ at $k=0.1$. This makes~\eqref{eq:slope-form} awkward to verify directly. The rescaled median behaves much better: $y'(k)$ stays well below $1$, with $y'(0^+)=e^{-\gamma}\pi^2/12\approx0.4618$ (Lemma~\ref{lem:origin}), $y'(0.25)\approx0.7357$ and $y'(0.52)\approx0.9167$. Using an exact series for $y'$ (Proposition~\ref{prop:identities}) we prove $y'<1$ by hand on $(0,0.25]$ (Proposition~\ref{prop:small-k}). On $[0.25,0.52]$ we prove it with four interval-arithmetic checks (\S\ref{sec:lower}).
 
\emph{Middle range.} On $[0.52,6.05]$ we return to~\eqref{eq:slope-form} and use the convexity of $\nu$. On a subinterval $[a,b]$ it gives $\nu'(k)\le\nu'(b)$, and it bounds $\nu(k)$ from below by its tangent line at $a$. With $\nu(a)$, $\nu'(a)$ and $\nu'(b)$ computed rigorously from the exact series, ten subintervals suffice (\S\ref{sec:upper}).
 
Every numerical inequality is checked in $35$-digit outward-rounded interval arithmetic by a short Python script that accompanies this paper. All decimal constants printed below as upper (lower) bounds are rounded up (down).
 
\subsection*{Organization}
Section~\ref{sec:series} derives the series identities, describes the behaviour at the origin and proves that $y$ is increasing. Section~\ref{sec:ends} treats $k\le0.25$ and $k\ge6.05$. Section~\ref{sec:middle} describes the certification and covers $[0.25,6.05]$. Section~\ref{sec:remarks} contains remarks on convexity and on open questions.
 
\section{Exact series identities}\label{sec:series}
 
\subsection{\texorpdfstring{A positive series for $P$}{A positive series for P}}
The usual power series
\[
  \int_0^x t^{k-1}e^{-t}\,dt=\sum_{n\ge0}\frac{(-1)^n x^{k+n}}{n!\,(k+n)}
\]
alternates in sign, which is unpleasant for proving inequalities. We use instead the series~\cite[Eq.~8.7.1]{DLM}
\begin{equation}\label{eq:bourguet}
  P(k,x) = \frac{e^{-x}x^k}{\Gamma(k+1)}\,S(k,x), \qquad S(k,x) := \sum_{n=0}^\infty \frac{x^n}{(k+1)_n},
\end{equation}
valid for all $k>0$ and $x>0$. Here $(k+1)_n=(k+1)(k+2)\cdots(k+n)$ is the rising factorial, with $(k+1)_0=1$. Every term is positive, and since $(k+1)_n\ge n!$ the series converges at least as fast as that of $e^x$. For an elementary derivation, see \cite{TO27}.
 
We use the shifted harmonic sums
\[
  H_{k,n} := \sum_{j=1}^n \frac{1}{k+j} = \psi(k+n+1)-\psi(k+1), \qquad n\ge1,
\]
where $\psi=\Gamma'/\Gamma$, and the function
\[
  h(k) := \frac{\log\Gamma(k+1)}{k}, \qquad k>0.
\]
 
\begin{proposition}\label{prop:identities}
Let $k>0$, $x=\nu(k)$ and $y=y(k)=2^{1/k}x$. Then
\begin{align}
  \nu'(k) &= \frac{x}{k}\Bigl[ S(k,x)\bigl(\psi(k+1)-\log x\bigr) + \sum_{n=1}^\infty \frac{x^n}{(k+1)_n}H_{k,n}\Bigr], \label{eq:nu-prime-series}\\
  y'(k) &= \frac{y}{k}\Bigl[ S(k,x)\bigl(\psi(k+1)-\log y\bigr) + \sum_{n=1}^\infty \frac{x^n}{(k+1)_n}\Bigl(\frac{\log 2}{k}+H_{k,n}\Bigr)\Bigr], \label{eq:y-prime-series}\\
  y'(k) &= yS(k,x)\,h'(k) - \frac{yS(k,x)}{k^2}\bigl(x-\log S(k,x)\bigr) + \frac{y}{k}\sum_{n=1}^\infty \frac{x^n}{(k+1)_n}\Bigl(\frac{\log 2}{k}+H_{k,n}\Bigr). \label{eq:y-prime-h}
\end{align}
Every term in~\eqref{eq:nu-prime-series} is positive. In particular $\nu'(k)>0$.
\end{proposition}
 
\begin{proof}
Since $P$ is real-analytic on $(0,\infty)^2$ and $\partial_xP(k,x)=x^{k-1}e^{-x}/\Gamma(k)>0$, the implicit function theorem shows that $\nu$ is real-analytic, so all the derivatives below exist. Taking logarithms in~\eqref{eq:bourguet} along the curve $P(k,\nu(k))=\frac12$ gives
\begin{equation}\label{eq:log-P}
  -x + k\log x - \log\Gamma(k+1) + \log S(k,x) = -\log 2.
\end{equation}
Differentiating a single term in $k$ gives $\partial_k\bigl(x^n/(k+1)_n\bigr)=-H_{k,n}\,x^n/(k+1)_n$. This is bounded in absolute value by $\frac{n}{k+1}\frac{x^n}{n!}$, so we may differentiate term by term on compact subsets of $(0,\infty)^2$, and
\[
  S_k(k,x) = -\sum_{n\ge1}\frac{x^n}{(k+1)_n}H_{k,n}.
\]
Differentiating~\eqref{eq:median-def} directly gives $\partial_x\log P(k,x) = x^{k-1}e^{-x}/(\Gamma(k)P(k,x))$. By~\eqref{eq:bourguet} this equals $k/(xS(k,x))$. Implicit differentiation of~\eqref{eq:log-P} in $k$ therefore yields
\[
  \frac{k}{xS(k,x)}\,\nu'(k) + \log x - \psi(k+1) + \frac{S_k(k,x)}{S(k,x)} = 0,
\]
which rearranges to~\eqref{eq:nu-prime-series}.
 
For~\eqref{eq:y-prime-series}, write $y'(k)=2^{1/k}\bigl(\nu'(k)-\frac{\log 2}{k^2}x\bigr)$ and $\log x=\log y-\frac{\log2}{k}$, and substitute~\eqref{eq:nu-prime-series}. The terms in $\frac{\log 2}{k}$ combine to $\frac{\log2}{k}(S-1)=\frac{\log 2}{k}\sum_{n\ge1}x^n/(k+1)_n$, which gives~\eqref{eq:y-prime-series}.
 
For~\eqref{eq:y-prime-h}, note that $k\log x+\log 2=k\log y$, so~\eqref{eq:log-P} can be written as
\[
  \log y = h(k) + \frac{x-\log S(k,x)}{k}.
\]
Since $h'(k)=(\psi(k+1)-h(k))/k$, this gives $\psi(k+1)-\log y = k\,h'(k)-(x-\log S)/k$. Inserting this into~\eqref{eq:y-prime-series} gives~\eqref{eq:y-prime-h}.
 
Finally, positivity. The integral representations of $\psi$ and $\log$ in~\cite[\S5.9]{DLM} give
\[
  \psi(k+1)-\log k = \int_0^\infty e^{-kt}\Bigl(\frac1t-\frac{1}{e^t-1}\Bigr)dt > 0.
\]
Together with $\nu(k)<k$~\cite{CR86}, this shows $\psi(k+1)>\log x$. All other terms in~\eqref{eq:nu-prime-series} are obviously positive.
\end{proof}
 
\subsection{Monotonicity lemmas and the behaviour at the origin}
The next lemma is elementary. The concavity of $h$ also appears inside the proof of~\cite[Lemma~4]{Lyo23}.
 
\begin{lemma}\label{lem:h-concave}
For all $k>0$ we have $h'(k)>0$ and $h''(k)<0$. Moreover $h'(0^+)=\pi^2/12$.
\end{lemma}
 
\begin{proof}
Since $\frac{d}{du}\log\Gamma(1+ku)=k\,\psi(1+ku)$ and $\log\Gamma(1)=0$, we have $h(k)=\int_0^1\psi(1+ku)\,du$. The polygamma series $\psi_1(z)=\sum_{m\ge0}(z+m)^{-2}>0$ and $\psi_2(z)=-2\sum_{m\ge0}(z+m)^{-3}<0$~\cite[\S5.15]{DLM} justify differentiating under the integral, and give
\[
  h'(k)=\int_0^1u\,\psi_1(1+ku)\,du>0, \qquad h''(k)=\int_0^1u^2\,\psi_2(1+ku)\,du<0.
\]
Letting $k\to0^+$ gives $h'(0^+)=\frac12\psi_1(1)=\frac{\pi^2}{12}$.
\end{proof}
 
\begin{lemma}\label{lem:origin}
For $0<k<1$ we have
\[
  0<\nu(k)<e^{1+h(k)}\,2^{-1/k}.
\]
Consequently $\nu(0^+)=0$, $y(0^+)=e^{-\gamma}$ and $y'(0^+)=e^{-\gamma}\pi^2/12$.
\end{lemma}
 
\begin{proof}
Write $x=\nu(k)$ and $S=S(k,x)$. Since $1\le S\le e^x$ (because $(k+1)_n\ge n!$), we have $0\le x-\log S\le x$. By~\eqref{eq:log-P},
\[
  k\log x = x+\log\Gamma(k+1)-\log S-\log2\le x+\log\Gamma(k+1)-\log 2.
\]
Hence $x\le e^{x/k}\,\Gamma(k+1)^{1/k}\,2^{-1/k}$. Since $x<k$~\cite{CR86}, we have $e^{x/k}<e$, and the stated bound follows because $\Gamma(k+1)^{1/k}=e^{h(k)}$. As $k\to0^+$ we have $h(k)\to\psi(1)=-\gamma$, so $x=O(2^{-1/k})$. In particular $x\to0$ and $x/k^m\to0$ for every $m$.
 
Next, $\log y=h(k)+(x-\log S)/k$ (see the proof of Proposition~\ref{prop:identities}), and $0\le(x-\log S)/k\le x/k\to0$. So $\log y\to-\gamma$.
 
Finally, look at the three terms of~\eqref{eq:y-prime-h}. The first is $ySh'(k)$, and it tends to $e^{-\gamma}\cdot1\cdot\frac{\pi^2}{12}$ by Lemma~\ref{lem:h-concave}. The second lies between $-ySx/k^2$ and $0$, so it tends to $0$. For the third, use $H_{k,n}\le n$ and $\sum_{n\ge1}x^n/(k+1)_n\le e^x-1\le xe^x$ and $\sum_{n\ge1}nx^n/(k+1)_n\le xe^x$. These give a bound of $\frac yk\,xe^x\bigl(\frac{\log2}{k}+1\bigr)$, which tends to $0$.
\end{proof}
 
\begin{lemma}\label{lem:y-increasing}
$y'(k)>0$ for all $k>0$. Consequently $y$ and $\nu$ are both strictly increasing on $(0,\infty)$.
\end{lemma}
 
\begin{proof}
(That $\nu$ increases is already contained in Proposition~\ref{prop:identities}.)
 
\emph{Case 1: $k\ge\log 2$.} Since $\nu$ is strictly convex~\cite{BP08} and $\nu(0^+)=0$ (Lemma~\ref{lem:origin}), the mean value theorem shows that the slope of $\nu$ at $k$ exceeds the slope of the chord from the origin: $\nu'(k)>\nu(k)/k$. For $k\ge\log2$ this is at least $\frac{\log 2}{k^2}\nu(k)$, so $y'(k)=2^{1/k}\bigl(\nu'(k)-\frac{\log2}{k^2}\nu(k)\bigr)>0$.
 
\emph{Case 2: $0<k\le\log 2$.} Start from~\eqref{eq:y-prime-h}, drop the positive contribution of the $H_{k,n}$, use $\sum_{n\ge1}x^n/(k+1)_n=S-1$, and divide by $yS/k$:
\[
  \frac{k}{yS}\,y'(k) > k\,h'(k) + \frac{\log 2}{k}\Bigl(1-\frac1S\Bigr) - \frac{x-\log S}{k}.
\]
Since $S>1+\frac{x}{k+1}$ and $\log(1+u)\ge\frac{u}{1+u}$, both $1-1/S$ and $\log S$ exceed $\frac{x}{k+1+x}$. Hence
\begin{equation}\label{eq:y-inc-step}
  \frac{k}{yS}\,y'(k) > k\,h'(k) + q(k)\,(\log 2-k-x), \qquad q(k):=\frac{x}{k(k+1+x)}.
\end{equation}
On $[0,1]$, the convex function $\nu$ lies below its chord from $(0,0)$ to $(1,\log2)$, so $x\le k\log 2$ for $0<k\le 1$. Let
\[
  k_0 := \frac{\log 2}{1+\log 2}\approx 0.40938.
\]
\begin{itemize}
  \item If $0<k\le k_0$, then $k+x\le k(1+\log2)\le\log 2$. Both terms on the right of~\eqref{eq:y-inc-step} are then nonnegative and the first is positive.
  \item If $k_0\le k\le\log2$, Lemma~\ref{lem:h-concave} gives $h'(k)\ge h'(\log 2)>0.4953$. Using $x\le k\log2$,
  \[
    q(k)=\frac{1}{k(k+1)/x+k}\le\frac{\log2}{k(1+\log2)+1}\le\frac{\log 2}{k_0(1+\log 2)+1}=k_0<0.4094.
  \]
  Moreover $k+x-\log 2\le k(1+\log 2)-\log 2$, and the right side is $\ge0$ on this range. So the second term in~\eqref{eq:y-inc-step} is at least $-0.4094\bigl(k(1+\log2)-\log2\bigr)$, whatever the sign of $\log2-k-x$. The right side of~\eqref{eq:y-inc-step} is therefore at least the affine function
  \[
    0.4953\,k - 0.4094\bigl(k(1+\log 2)-\log 2\bigr).
  \]
  This function exceeds $0.2027$ at $k=k_0$ and $0.1466$ at $k=\log 2$, so it is positive on $[k_0,\log2]$. \qedhere
\end{itemize}
\end{proof}
 
\section{The two ends}\label{sec:ends}
 
\begin{proposition}[Large $k$]\label{prop:large-k}
$A'(k)<0$ for all $k\ge 6.05$.
\end{proposition}
 
\begin{proof}
We use $\nu'(k)<1$~\cite{BP06} and $\nu(k)>k-\frac13$~\cite{CR86}. Put $t=\frac{\log 2}{k}$. Then
\[
  R(k) > e^{-t} + \frac{\log 2}{k^2}\Bigl(k-\frac13\Bigr) = e^{-t}+t-\frac{t^2}{3\log 2}.
\]
Since $e^{-t}>1-t+\frac{t^2}{2}-\frac{t^3}{6}$ for $t>0$,
\[
  R(k) > 1 + t^2\Bigl(\frac12-\frac{1}{3\log 2}-\frac t6\Bigr).
\]
The bracket is positive exactly when $t<3-\frac{2}{\log 2}$, that is, when
\[
  k > \frac{(\log 2)^2}{3\log 2-2} = 6.04788\ldots.
\]
So $R(k)>1>\nu'(k)$ for $k\ge6.05$.
\end{proof}
 
\begin{proposition}[Small $k$]\label{prop:small-k}
$A'(k)<0$ for all $k\in(0,0.25]$.
\end{proposition}
 
\begin{proof}
Fix $k\in(0,0.25]$. By Lemma~\ref{lem:y-increasing},
\[
  x\le x_0:=\nu(0.25) \qquad\text{and}\qquad y\le y_0:=y(0.25)=16x_0.
\]
Since $(k+1)_n\ge n!$, we have $S(k,x)\le e^x\le e^{x_0}$. In particular $x-\log S\ge0$, so the middle term of~\eqref{eq:y-prime-h} is $\le0$ and we drop it. By Lemma~\ref{lem:h-concave}, $h'(k)\le\pi^2/12$. It remains to bound the last sum in~\eqref{eq:y-prime-h}. We treat the term $n=1$ and the terms $n\ge2$ separately, writing $x=2^{-1/k}y$ throughout.
 
\emph{The term $n=1$.} This term equals $y^2g_1(k)$, where
\[
  g_1(k) := \frac{2^{-1/k}}{k(k+1)}\Bigl(\frac{\log2}{k}+\frac{1}{k+1}\Bigr) = \frac{2^{-1/k}}{k^2}\Bigl(\frac{\log 2}{k+1}+\frac{k}{(k+1)^2}\Bigr).
\]
The prefactor $2^{-1/k}/k^2$ has derivative $2^{-1/k}k^{-4}(\log 2-2k)$, which is positive for $k<\frac{\log2}{2}\approx0.347$. So on $(0,0.25]$ the prefactor is at most its value at $0.25$, which is $2^{-4}/0.25^2=1$. With $u=\frac1{k+1}$, the bracket equals $(1+\log2)u-u^2\le\bigl(\frac{1+\log2}{2}\bigr)^2$. Hence $g_1(k)\le\bigl(\frac{1+\log 2}{2}\bigr)^2$.
 
\emph{The terms $n\ge2$.} Here $(k+1)_n\ge(k+1)(k+2)\frac{n!}{2}$ and $H_{k,n}\le\frac{n}{k+1}$. We also use $e^x-1-x\le\frac{x^2}{2}e^x$ and $e^x-1\le xe^x$. Then
\begin{align}
  \frac yk\sum_{n\ge2}\frac{x^n}{(k+1)_n}\Bigl(\frac{\log 2}{k}+H_{k,n}\Bigr)
  &\le \frac{2y}{k(k+1)(k+2)}\notag\\ &\qquad\times\Bigl[\frac{\log2}{k}(e^x-1-x)+\frac{x}{k+1}(e^x-1)\Bigr]\notag\\
  &\le \frac{yx^2e^x}{k(k+1)(k+2)}\Bigl(\frac{\log2}{k}+\frac{2}{k+1}\Bigr) = y^3e^xg_2(k),\notag
\end{align}
with
\[
  g_2(k):=\frac{2^{-2/k}}{k^2}\Bigl(\frac{\log 2}{(k+1)(k+2)}+\frac{2k}{(k+1)^2(k+2)}\Bigr).
\]
The prefactor $2^{-2/k}/k^2$ is increasing for $k<\log 2$, so it is at most $2^{-8}/0.25^2=\frac1{16}$. The bracket is at most $\frac{\log2}{2}+\frac{2\cdot0.25}{2}$. Hence $g_2(k)\le\frac{\log2+0.5}{32}$.
 
Putting the pieces together, for all $k\in(0,0.25]$,
\[
  y'(k)\le y_0e^{x_0}\frac{\pi^2}{12} + y_0^2\Bigl(\frac{1+\log2}{2}\Bigr)^2 + y_0^3e^{x_0}\,\frac{\log 2+0.5}{32}.
\]
The certified enclosure $x_0=\nu(0.25)\in[0.0436738023,\,0.0436738024]$ (\S\ref{sec:cert}) gives $y_0<0.698781$. Interval arithmetic then shows that the right-hand side is at most $0.963626<1$.
\end{proof}
 
The argument uses one certified number, $\nu(0.25)$. Everything else is explicit.
 
\section{\texorpdfstring{The middle range $[0.25,6.05]$}{The middle range [0.25, 6.05]}}\label{sec:middle}
 
\subsection{How the numbers are certified}\label{sec:cert}
All computations use the interval arithmetic of the Python library \texttt{mpmath}~\cite{mpmath} (module \texttt{mpmath.iv}) at $35$ significant digits. This module rounds every operation outward, so each computed interval contains the true value. The only special functions needed are $\psi$ and $\log\Gamma$. We enclose both from scratch, as described below, rather than relying on library routines.
 
\emph{The series $S$ and $H$.} For given $k$ and $x$, write $t_n=x^n/(k+1)_n$ and $H(k,x):=\sum_{n\ge1}t_nH_{k,n}$. We sum $S$ and $H$ up to $N=80$ and put $r=x/(k+N+1)$. In our range $r<1$. Since $t_{N+j}\le t_Nr^j$ and $H_{k,N+j}\le H_{k,N}+\frac{j}{k+N+1}$, the tails satisfy
\begin{equation}\label{eq:tails}
\begin{gathered}
  0<\sum_{n>N}t_n\le t_N\frac{r}{1-r}, \\
  0<\sum_{n>N}t_nH_{k,n}\le t_N\Bigl(H_{k,N}\frac{r}{1-r}+\frac{1}{k+N+1}\frac{r}{(1-r)^2}\Bigr).
\end{gathered}
\end{equation}
 
\emph{$\psi$ and $\log\Gamma$.} For $z>0$ and $M=25$ we use $\psi(z)=\psi(z+M)-\sum_{j=0}^{M-1}\frac1{z+j}$ and $\log\Gamma(z)=\log\Gamma(z+M)-\sum_{j=0}^{M-1}\log(z+j)$. For $w=z+M>25$ we then use the expansions~\cite[\S5.11]{DLM}
\begin{align}
  \psi(w) &= \log w-\frac{1}{2w}-\sum_{m=1}^{6}\frac{B_{2m}}{2m\,w^{2m}} + R_\psi(w), \label{eq:psi-em}\\
  \log\Gamma(w) &= \Bigl(w-\frac12\Bigr)\log w-w+\frac12\log(2\pi)+\sum_{m=1}^{6}\frac{B_{2m}}{2m(2m-1)w^{2m-1}} + R_\Gamma(w). \label{eq:lgamma-em}
\end{align}
For real $w>0$, each remainder has the sign of the first omitted term and is smaller in absolute value~\cite[\S5.11(ii)]{DLM}. Since $B_{14}=\frac76>0$, this gives
\[
  R_\psi(w)\in\Bigl[-\frac{B_{14}}{14w^{14}},\,0\Bigr], \qquad R_\Gamma(w)\in\Bigl[0,\,\frac{B_{14}}{182\,w^{13}}\Bigr].
\]
The resulting enclosures of $\psi$, $\log\Gamma$, and hence of $h'(k)=\bigl(\psi(k+1)-\log\Gamma(k+1)/k\bigr)/k$, are narrower than $10^{-19}$ on the range we need.
 
\emph{The median and its derivative.} Since $x\mapsto P(k,x)$ is increasing, checking $P(k,x_L)<\frac12<P(k,x_U)$ in interval arithmetic proves $\nu(k)\in[x_L,x_U]$. We use intervals of half-width $10^{-18}$. A floating-point root finder only supplies the candidate centre and plays no role in the proof. Inserting the enclosures of $\nu(k)$, $S$, $H$ and $\psi(k+1)$ into~\eqref{eq:nu-prime-series} gives an enclosure of $\nu'(k)$.
 
\subsection{\texorpdfstring{The lower part $[0.25,0.52]$}{The lower part [0.25, 0.52]}}\label{sec:lower}
On this range we prove $y'<1$ from~\eqref{eq:y-prime-h}. Fix a subinterval $[a,b]$. By Lemma~\ref{lem:y-increasing}, for $k\in[a,b]$ we have $x\in[x_a,x_b]:=[\nu(a),\nu(b)]$ and $y\in[y_a,y_b]:=[y(a),y(b)]$. Since $S(k,x)$ decreases in $k$ and increases in $x$, it lies between the constants
\[
  S_{\rm lo} := 1+\frac{x_a}{b+1}
  \qquad\text{and}\qquad
  S_{\rm hi} := 1+\frac{x_b}{a+1}+\frac{x_b^2}{(a+1)(a+2)}\Bigl(1-\frac{x_b}{a+3}\Bigr)^{-1}.
\]
For the lower bound we keep only two terms of the series. For the upper bound we compare the terms $n\ge2$ with a geometric series of ratio $x_b/(a+3)$.
 
The first and second terms of~\eqref{eq:y-prime-h} partly cancel, and the bound would be too weak if we threw this cancellation away. To keep it, we use the elementary inequality
\begin{equation}\label{eq:log-ineq}
  \log(1+u) \le u-\frac{u^2}{2(1+u)}, \qquad u>0.
\end{equation}
It holds because the difference $f(u)=u-\frac{u^2}{2(1+u)}-\log(1+u)$ has $f(0)=0$ and $f'(u)=\frac{u^2}{2(1+u)^2}>0$. Apply~\eqref{eq:log-ineq} with $u=S-1=\frac{x}{k+1}+\sum_{n\ge2}t_n$, and use $u\ge\frac{x}{k+1}$ and $1+u\le S_{\rm hi}$. This gives
\[
  x-\log S \ge \frac{k}{k+1}x + \frac{x^2}{2S_{\rm hi}(k+1)^2} - \sum_{n\ge2}\frac{x^n}{(k+1)_n}.
\]
Now do the following:
\begin{itemize}
  \item multiply this by $-yS/k^2$, using $S\ge S_{\rm lo}$ on the two positive terms and $S\le S_{\rm hi}$ on the sum;
  \item add the last sum of~\eqref{eq:y-prime-h};
  \item substitute $x=2^{-1/k}y$;
  \item bound the terms $n\ge3$ geometrically, using $(k+1)_n\ge(k+1)_3(k+4)^{n-3}$, $H_{k,n}\le H_{k,3}+\frac{n-3}{k+4}$ and the ratio $r(k):=\frac{x_b}{k+4}<1$.
\end{itemize}
Grouping by powers of $y$, we find for all $k\in[a,b]$
\begin{equation}\label{eq:lower-bound}
  y'(k)\le y_bS_{\rm hi}\,h'(a) + y^2c_1(k)+y^3c_2(k)+y^4c_3(k),
\end{equation}
where we used that $h'$ is decreasing, and
\begin{align*}
  c_1(k) &:= \frac{2^{-1/k}}{k(k+1)}\Bigl(\frac{\log2}{k}+\frac{1}{k+1}-S_{\rm lo}\Bigr),\\
  c_2(k) &:= \frac{2^{-2/k}}{k(k+1)}\Bigl[\frac{1}{k+2}\Bigl(\frac{S_{\rm hi}+\log 2}{k}+H_{k,2}\Bigr)-\frac{S_{\rm lo}}{2S_{\rm hi}\,k(k+1)}\Bigr],\\
  c_3(k) &:= \frac{2^{-3/k}}{k\,(k+1)_3}\Bigl[\frac{(S_{\rm hi}+\log2)/k+H_{k,3}}{1-r(k)}+\frac{r(k)}{(k+4)(1-r(k))^2}\Bigr].
\end{align*}
The term $y^2c_1$ collects the $n=1$ term of the series together with the main negative term. The term $y^3c_2$ collects the $n=2$ term together with the quadratic correction from~\eqref{eq:log-ineq}. The term $y^4c_3$ is the tail.
 
To bound the right side of~\eqref{eq:lower-bound} over $[a,b]$, we split $[a,b]$ into $32$ equal pieces and evaluate each $c_j$ in interval arithmetic on each piece. This gives an upper bound $\bar c_j$ for $\sup_{[a,b]}c_j$. We then use $y^{j+1}c_j(k)\le y_b^{j+1}\bar c_j$ if $\bar c_j\ge0$, and $y^{j+1}c_j(k)\le y_a^{j+1}\bar c_j$ if $\bar c_j<0$. Table~\ref{tab:lower} shows the results.
 
\begin{table}[ht]
\centering
\caption{Upper bounds for $y'(k)$ on $[0.25,0.52]$ from~\eqref{eq:lower-bound}. The values of $\nu$ are certified to within $10^{-18}$ and shown rounded to $8$ decimals.}
\label{tab:lower}
\begin{tabular}{cccc}
\toprule
$[a,b]$ & $\nu(a)$ & $\nu(b)$ & $\sup_{[a,b]}y'\le$\\
\midrule
$[0.25,\,0.38]$  & $0.04367380$ & $0.12964497$ & $0.984941$\\
$[0.38,\,0.44]$  & $0.12964497$ & $0.17710951$ & $0.984079$\\
$[0.44,\,0.485]$ & $0.17710951$ & $0.21465827$ & $0.989428$\\
$[0.485,\,0.52]$ & $0.21465827$ & $0.24474501$ & $0.990338$\\
\bottomrule
\end{tabular}
\end{table}
 
For comparison, the true values at the right endpoints are $y'(0.38)\approx0.858$, $y'(0.44)\approx0.889$, $y'(0.485)\approx0.906$ and $y'(0.52)\approx0.917$.
 
\subsection{\texorpdfstring{The upper part $[0.52,6.05]$}{The upper part [0.52, 6.05]}}\label{sec:upper}
Here we verify the slope inequality~\eqref{eq:slope-form} directly, using the convexity of $\nu$ through the following criterion.
 
\begin{lemma}\label{lem:conv-conc}
Let $0<a<b$, and put $s:=\nu'(a)$ and $c:=a\nu'(a)-\nu(a)$. Define
\[
  R_a(k) := 2^{-1/k}+\frac{s\log2}{k}-\frac{c\log2}{k^2}.
\]
If $2c\ge(\log2)\,2^{-1/b}$ and $\nu'(b)<\min\bigl(R(a),R_a(b)\bigr)$, then $\nu'(k)<R(k)$ for all $k\in[a,b]$.
\end{lemma}
 
\begin{proof}
By convexity~\cite{BP08}, for $k\in[a,b]$ we have $\nu'(k)\le\nu'(b)$, and $\nu$ lies above its tangent at $a$: $\nu(k)\ge sk-c$. Substituting the tangent bound into~\eqref{eq:slope-form} gives $R(k)\ge R_a(k)$, with equality at $k=a$.
 
In the variable $u=1/k\in[1/b,1/a]$, the function $G(u):=R_a(1/u)=2^{-u}+(s\log2)u-(c\log 2)u^2$ satisfies
\[
  G''(u)=(\log 2)\bigl((\log2)\,2^{-u}-2c\bigr)\le(\log2)\bigl((\log2)\,2^{-1/b}-2c\bigr)\le0.
\]
So $G$ is concave and attains its minimum over $[1/b,1/a]$ at an endpoint. Therefore
\[
  R(k)\ge R_a(k)\ge\min\bigl(R(a),R_a(b)\bigr)>\nu'(b)\ge\nu'(k)
\]
for all $k\in[a,b]$.
\end{proof}
 
We compute $\nu(a)$, $\nu'(a)$ and $\nu'(b)$ as in \S\ref{sec:cert}, and evaluate both hypotheses of Lemma~\ref{lem:conv-conc} in interval arithmetic. They hold on all ten subintervals in Table~\ref{tab:upper}. In every row the minimum is attained at $R(a)$, and the margin $\min(R(a),R_a(b))-\nu'(b)$ is at least $1.5\times10^{-4}$.
 
\begin{table}[ht]
\centering
\small
\setlength{\tabcolsep}{4pt}
\caption{Verification of Lemma~\ref{lem:conv-conc} on $[0.52,6.05]$. Here $\nu(a)$ is rounded to $8$ decimals. The other columns are certified bounds, rounded outward.}
\label{tab:upper}
\begin{tabular}{cccccc}
\toprule
$[a,b]$ & $\nu(a)$ & $\nu'(b)\le$ & $\min(R(a),R_a(b))\ge$ & margin $\ge$ & $2c-\frac{\log2}{2^{1/b}}\ge$\\
\midrule
$[0.52,\,0.565]$ & $0.24474501$ & $0.889569$ & $0.891074$ & $0.001506$ & $0.21114$\\
$[0.565,\,0.62]$ & $0.28433326$ & $0.909057$ & $0.910611$ & $0.001555$ & $0.20992$\\
$[0.62,\,0.69]$  & $0.33381922$ & $0.927607$ & $0.928880$ & $0.001273$ & $0.20575$\\
$[0.69,\,0.78]$  & $0.39813655$ & $0.944538$ & $0.945846$ & $0.001309$ & $0.19879$\\
$[0.78,\,0.90]$  & $0.48243012$ & $0.959568$ & $0.960840$ & $0.001273$ & $0.18773$\\
$[0.90,\,1.08]$  & $0.59674305$ & $0.973117$ & $0.973592$ & $0.000475$ & $0.16890$\\
$[1.08,\,1.36]$  & $0.77080196$ & $0.984021$ & $0.984400$ & $0.000380$ & $0.14395$\\
$[1.36,\,1.86]$  & $1.04499010$ & $0.992111$ & $0.992311$ & $0.000200$ & $0.10904$\\
$[1.86,\,2.95]$  & $1.53936531$ & $0.997166$ & $0.997318$ & $0.000152$ & $0.06392$\\
$[2.95,\,6.05]$  & $2.62419943$ & $0.999395$ & $0.999613$ & $0.000219$ & $0.01676$\\
\bottomrule
\end{tabular}
\end{table}
 
\subsection{Proof of Theorem~\ref{thm:main}}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The intervals $(0,0.25]$, $[0.25,0.52]$, $[0.52,6.05]$ and $[6.05,\infty)$ cover $(0,\infty)$. On them, $A'<0$ holds by, respectively:
\begin{itemize}
  \item Proposition~\ref{prop:small-k};
  \item Table~\ref{tab:lower}, since $A'=y'-1$;
  \item Lemma~\ref{lem:conv-conc} and Table~\ref{tab:upper};
  \item Proposition~\ref{prop:large-k}.
\end{itemize}
So $A$ is strictly decreasing on $(0,\infty)$. By~\eqref{eq:A-limits}, $\log2-\frac13<A(k)<e^{-\gamma}$ for every $k>0$, which is~\eqref{eq:lyon-bounds}.
\end{proof}
 
\section{Remarks and open questions}\label{sec:remarks}
 
\begin{remark}[$A$ is not convex]\label{rem:convex}
Lyon~\cite{Lyo21} suggested proving the conjecture by showing that $A$ is convex. That cannot work on all of $(0,\infty)$, because $A$ is not convex near the origin. Indeed, by Lemma~\ref{lem:origin}, $y'(0^+)=e^{-\gamma}\pi^2/12>0.4617$. On the other hand, evaluating~\eqref{eq:y-prime-series} in interval arithmetic as in \S\ref{sec:cert} gives $y'(0.05)<0.4585$. By the mean value theorem, $A''=y''$ is negative somewhere in $(0,0.05)$, so $A'$ is not increasing there. (Pushing the expansion of Lemma~\ref{lem:origin} one order further gives
\[
  y''(0^+)=e^{-\gamma}\bigl(h'(0^+)^2+h''(0^+)\bigr)=e^{-\gamma}\Bigl(\frac{\pi^4}{144}-\frac{2\zeta(3)}{3}\Bigr)\approx-0.0701,
\]
because $h''(0^+)=\psi_2(1)/3=-\frac23\zeta(3)$. We do not need this.) Numerically, $y'$ decreases from $0.46178$ at $0^+$ to a minimum of about $0.45833$ at $k_1\approx0.0569$. Sampling at many points up to $k=40$ suggests that it increases from then on. So it seems likely that $A$ is concave on $(0,k_1]$ and convex on $[k_1,\infty)$.
\end{remark}
 
Two questions remain. First, is $A$ convex on $[k_1,\infty)$, so that it has exactly one inflection point? Second, can the interval-arithmetic part of the proof on $[0.25,6.05]$ be replaced by a purely symbolic argument? One possible route is a sharp global upper bound for $\nu'(k)$ that captures the asymptotic defect $1-\nu'(k)\sim\frac{8}{405k^2}$.
 
\subsection*{Code availability}
The Python script \texttt{verify.py}, which accompanies this paper, carries out every interval computation above in under a second. It also certifies the numerical claims made in Remarks~\ref{rem:slope} and~\ref{rem:convex}.
 
\subsection*{Use of AI tools}
During the preparation of this paper, the author used Gemini Neon (High) as a research and programming assistant to explore proof strategies, implement the $35$-digit directed-rounding interval-arithmetic verification in \texttt{mpmath.iv}, and draft parts of the exposition. Following the author's suggestion to employ the all-positive Kummer--Bourguet series for the lower incomplete gamma function, Neon helped derive the resulting series identities for $\nu'(k)$ and $y'(k)$, reducing an initial $50$-interval verification to $14$ intervals. Subsequently, Claude (Opus 5.5 High) was used to proofread the manuscript. It independently recomputed the numerical results and flagged a few errors, none of which affects the main theorem:
\begin{itemize}
  \item an incorrect convexity claim in the concluding remarks;
  \item some inaccurate numerical side remarks in the introduction;
  \item a sign slip in Lemma~\ref{lem:y-increasing};
  \item the rounding direction of several printed bounds.
\end{itemize}
\textbf{These errors have been corrected}. Claude also helped revise the exposition and the verification code.

\end{document}